\documentclass{amsart}
\usepackage{setspace}
\usepackage{a4}
\usepackage{amsthm}
\usepackage{latexsym}
\usepackage{amsfonts}
\usepackage{graphicx}
\usepackage{textcomp}
\usepackage{cite}
\usepackage{enumerate}
\usepackage{amssymb}
\usepackage{hyperref}
\usepackage{amsmath}
\usepackage{tikz}
\usepackage[mathscr]{euscript}
\usepackage{mathtools}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem] {Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newtheorem{problem}[theorem]{Problem}

\title{This is the title}
\usepackage{fancyhdr}

\begin{document}
\hrule\hrule\hrule\hrule\hrule
\vspace{0.3cm}	
\begin{center}
{\bf\large{{Noncommutative Gershgorin Disk Theorem}}}\\
\vspace{0.3cm}
\hrule\hrule\hrule\hrule\hrule
\vspace{0.3cm}
\textbf{K. Mahesh Krishna}\\
School of Mathematics and Natural Sciences\\
Chanakya University Global Campus\\
NH-648, Haraluru Village\\
Devanahalli Taluk, 	Bengaluru  North District\\
Karnataka State, 562 110, India\\
Email: kmaheshak@gmail.com\\

Date: \today
\end{center}

\hrule\hrule
\vspace{0.5cm}
\textbf{Abstract}: We derive a noncommutative version of the Gershgorin disk theorem for the special spectrum of a matrix over unital Banach algebras. We observe that the exact noncommutative analogue version of Gershgorin disk theorem fails.



\hrule

\hrule
\section{Introduction}
Let $A=[a_{j,k}]_{1\leq j\leq n, 1\leq k \leq n} \in \mathbb{M}_n(\mathbb{C})$. For $1\leq j \leq n$, define the deleted row sum 
\begin{align*}
	r_j(A)\coloneqq\sum_{k=1, k \neq j}^{n}|a_{j,k}|.
\end{align*}
Let $\sigma(A)$ be the set of all eigenvalues of $A$. In 1931, Gershgorin proved a breakthrough result known as the Gershgorin disk theorem, which remains one of the greatest results in matrix theory and is also established as an area of research \cite{GERSHGORIN, VARGA}.
\begin{theorem} \cite{GERSHGORIN, HORNJOHNSON, VARGA, BRUALDIMELLENDORF} \label{GEIT} (\textbf{Gershgorin Eigenvalue Inclusion Theorem} or \textbf{Gershgorin Disk Theorem})
	For every $A=[a_{j,k}]_{1\leq j\leq n, 1\leq k \leq n}\in  \mathbb{M}_n(\mathbb{C})$,
	\begin{align*}
		\sigma(A)\subseteq \bigcup_{j=1}^n\{z \in \mathbb{C}: |z-a_{j, j}|\leq r_j(A)\}.
	\end{align*}
\end{theorem}
\begin{corollary} \cite{GERSHGORIN, HORNJOHNSON, VARGA, BRUALDIMELLENDORF} (\textbf{Spectral Radius Bound})
	For every $A=[a_{j,k}]_{1\leq j\leq n, 1\leq k \leq n}\in  \mathbb{M}_n(\mathbb{C})$,
	\begin{align*}
		\rho(A)\coloneqq \max\{|\lambda|: \lambda \in \sigma(A)\}\leq \max_{1\leq j \leq n}\left\{\sum_{k=1}^n|a_{j,k}|\right\}.
	\end{align*}	
\end{corollary}
It is natural to ask what is version of Theorems \ref{GEIT}  for matrices over Banach algebras? 
In this article, we derive noncommutative version of  Theorem \ref{GEIT}.

\section{Noncommutative Gershgorin Disk Theorem}
Let $\mathcal{A}$ be a unital Banach algebra. Let $\mathbb{M}_n(\mathcal{A})$ be the set of all $n$ by $n$ square matrices over $\mathcal{A}$. Unlike the complex case, the structure of matrices over arbitrary unital Banach algebras or even over C*-algebras or von Neumann algebras is very complicated, see \cite{KADISON1, KADISON2, GROVEPEDERSEN}.  
Let $A=[a_{j,k}]_{1\leq j\leq n, 1\leq k \leq n} \in \mathbb{M}_n(\mathcal{A})$. For $1\leq j \leq n$, define the deleted row sum 
\begin{align*}
	r_j(A)\coloneqq\sum_{k=1, k \neq j}^{n}\|a_{j,k}\|.
\end{align*}
We now introduce the special spectrum.
\begin{definition}
	Let $A \in \mathbb{M}_n(\mathcal{A})$. The (left) \textbf{noncommutative special spectrum} of $A$ is defined as 
	\begin{align*}
		\sigma_{\text{special}}(A)\coloneqq \{&u\in \mathcal{A}: A\textbf{x}=u\textbf{x} \text{ for some } \textbf{x}=(x_j)_{j=1}^n \in \mathcal{A}^n  \text{ such that there exists } 1\leq j \leq n\\
		& \text{so that  } x_j \text{ is invertible and } \max_{1\leq k \leq n, k \neq j}\|x_kx_j^{-1}\|\leq 1\}.
	\end{align*}
The (left) \textbf{noncommutative spectrum} of $A$ is defined as 
\begin{align*}
	\sigma(A)\coloneqq \{u\in \mathcal{A}: A\textbf{x}=u\textbf{x} \text{ for some } \textbf{x}=(x_j)_{j=1}^n \in \mathcal{A}^n, \textbf{x}\neq 0\}.
\end{align*}
\end{definition}
We clearly have 
\begin{align*}
\sigma_{\text{special}}(A)\subseteq 	\sigma(A).	
\end{align*}
In the case of complex matrices, special spectrum and spectrum coincide. Following examples show that this need not be the case over arbitrary C*-algebras. 
\begin{example}
	Let $\mathcal{A}$ be a unital Banach algebra. Let $a \in \mathcal{A}$. Then 
	\begin{align*}
			\sigma_{\text{special}}(0)=\{0\}
	\end{align*}
and 
\begin{align*}
	\sigma(0)= \{u\in \mathcal{A}: ux=0 \text{ for some } x \in \mathcal{A}, x\neq 0\}.
\end{align*}
By taking $\mathcal{A}\coloneqq \mathbb{M}_2(\mathbb{C})$ we see  that one cannot give a Gershgorin disk containment  for the noncommutative spectrum.
\end{example}
\begin{example}
	Let $\mathcal{A}$ be a unital Banach algebra.  Let $a \in \mathcal{A}$. Then 
	\begin{align*}
		\sigma_{\text{special}}(a)=\{a\}
	\end{align*}
	and 
	\begin{align*}
		\sigma(a) =\{u\in \mathcal{A}: (a-u)x=0 \text{ for some } x \in \mathcal{A}, x\neq 0\}.
	\end{align*}
\end{example}
\begin{example}
	 Let $0_n$ be the zero matrix in $\mathbb{M}_n(\mathcal{A})$. Then 
	 	\begin{align*}
	 	\sigma_{\text{special}}(0_n)=\{0\}
	 \end{align*}
 and 
 \begin{align*}
 	\sigma(0_n)= \{u\in \mathcal{A}: 0=u\textbf{x} \text{ for some } \textbf{x}=(x_j)_{j=1}^n \in \mathcal{A}^n, \textbf{x}\neq 0\}.
 \end{align*}
\end{example}
\begin{example}
	Let $I_n$ be the identity matrix in $\mathbb{M}_n(\mathcal{A})$. Then 
	 	\begin{align*}
		\sigma_{\text{special}}(I_n)=\{1\}
	\end{align*}
	and 
	\begin{align*}
		\sigma(I_n)= \{u\in \mathcal{A}: (I_n-u)\textbf{x}=0 \text{ for some } \textbf{x}=(x_j)_{j=1}^n \in \mathcal{A}^n, \textbf{x}\neq 0\}.
	\end{align*}
\end{example}
\begin{example}
	Let $a, b \in \mathcal{A}$. Then 
	\begin{align*}
	 	\sigma_{\text{special}}\left(\begin{pmatrix}
	 		a&0\\
	 		0&b\\
	 	\end{pmatrix}\right)
 =\{a,b\}
	\end{align*}
and 
	\begin{align*}
	\sigma\left(\begin{pmatrix}
		a&0\\
		0&b\\
	\end{pmatrix}\right)
	=\left\{u\in \mathcal{A}:\begin{pmatrix}
		ax\\
		by\\
	\end{pmatrix}=\begin{pmatrix}
		ux\\
		uy\\
	\end{pmatrix}
	\text{ for some } x, y \in \mathcal{A} \text{ with } x\neq 0\text{ or } y \neq 0\right\}.
\end{align*}
\end{example}
We now have the noncommutative version of Gershgorin disk theorem.
\begin{theorem}\label{1}
 (\textbf{Noncommutative Gershgorin Eigenvalue Inclusion Theorem} or \textbf{Noncommutative Gershgorin Disk Theorem})
Let $\mathcal{A}$ be a unital Banach algebra. For every $A=[a_{j,k}]_{1\leq j\leq n, 1\leq k \leq n}\in  \mathbb{M}_n(\mathcal{A})$,
\begin{align*}
\sigma_{\text{special}}(A)\subseteq \bigcup_{j=1}^n\{z \in \mathcal{A}: \|z-a_{j, j}\|\leq r_j(A)\}.
\end{align*}	
\end{theorem}
\begin{proof}
	Let $u \in \sigma_{\text{special}}(A)$. Choose a $\textbf{x}=(x_j)_{j=1}^n \in \mathcal{A}^n$ such that there exists $ 1\leq j \leq n$ 
 so that $x_j$  is invertible,  $\max_{1\leq k \leq n, k \neq j}\|x_kx_j^{-1}\|\leq 1$ and $A\textbf{x}=u\textbf{x}$. By looking at $j$-th coordinate, we get, 
 \begin{align*}
ux_j=\sum_{k=1}^{n} a_{j,k}x_k.
 \end{align*}
Then 
\begin{align*}
(u-a_{j,j})x_j=\sum_{k=1, k \neq j}^{n} a_{j,k}x_k.	
\end{align*}
Since $x_j$ is invertible, 
\begin{align*}
	u-a_{j,j}=\sum_{k=1, k \neq j}^{n} a_{j,k}x_kx_j^{-1}.
\end{align*}
By taking the norm, we get 
\begin{align*}
	\|u-a_{j,j}\|&=\left\|\sum_{k=1, k \neq j}^{n} a_{j,k}x_kx_j^{-1}\right\|\leq \sum_{k=1, k \neq j}^{n} \|a_{j,k}x_kx_j^{-1}\|\\
	&\leq  \sum_{k=1, k \neq j}^{n} \|a_{j,k}\|\|x_kx_j^{-1}\|\leq \left(\max_{1\leq k \leq n, k \neq j}\|x_kx_j^{-1}\|\right)\sum_{k=1, k \neq j}^{n} \|a_{j,k}\|\\
	&\leq \sum_{k=1, k \neq j}^{n} \|a_{j,k}\|=r_j(A).
\end{align*}
Therefore 
\begin{align*}
	u \in \{z \in \mathcal{A}: \|z-a_{j, j}\|\leq r_j(A)\}.	
\end{align*}
\end{proof}
\begin{corollary}  (\textbf{Noncommutative Spectral Radius Bound})
	For every $A=[a_{j,k}]_{1\leq j\leq n, 1\leq k \leq n}\in  \mathbb{M}_n(\mathcal{A})$,
	\begin{align*}
		\rho_{\text{special}}(A)\coloneqq \sup\{\|u\|: u \in \sigma_{\text{special}}(A)\}\leq \max_{1\leq j \leq n}\left\{\sum_{k=1}^n\|a_{j,k}\|\right\}.
	\end{align*}	
\end{corollary}
\begin{proof}
Let $u \in \sigma_{\text{special}}(A)$. Then there exists $1\leq j \leq n$ such that $\|u-a_{j, j}\|\leq r_j(A)$. But then 
\begin{align*}
	\|u\|\leq \|a_{j, j}\|+\|u-a_{j, j}\|=\sum_{k=1}^n\|a_{j,k}\|\leq \max_{1\leq j \leq n}\left\{\sum_{k=1}^n\|a_{j,k}\|\right\}.
\end{align*}
\end{proof}

\section{Noncommutative Brauer Oval (of Cassini) Problem}
In 1947, Brauer derived the following generalization of Theorem \ref{GEIT}, known as the Brauer oval (of Cassini) theorem, which uses two rows/columns to determine the radius of the oval.
\begin{theorem} \cite{BRAUER, BRAUER0, VARGA, MARCUSMINC, HORNJOHNSON} \label{BET} (\textbf{Brauer Eigenvalue Inclusion Theorem} or \textbf{Brauer Oval (of Cassini) Theorem})
	For every $A=[a_{j,k}]_{1\leq j\leq n, 1\leq k \leq n}\in  \mathbb{M}_n(\mathbb{C})$,
	\begin{align*}
		\sigma(A)\subseteq \bigcup_{j,k=1, j \neq k}^n\{z \in \mathbb{C}: |z-a_{j, j}||z-a_{k,k}|\leq r_j(A)r_k(A)\}.
	\end{align*}
\end{theorem}
It is known that Brauer theorem cannot be extended by considering three rows/columns \cite{VARGA}.  
Motivated from above theorem, we ask following problem.
\begin{problem}
What is noncommutative version of Brauer Oval (of Cassini) theorem?
\end{problem}
Note that we have considered only left eigenvalues. One can also consider right eigenvalues. Our techniques seem not to work for right eigenvalues. This leads to the following problem.
\begin{problem}
	What is noncommutative version of Gershgorin theorem for right eigenvalues?
\end{problem}
By applying Gershgorin disk theorem to the transpose of a matrix, one easily gets the folowing result. 
\begin{theorem} \cite{GERSHGORIN, HORNJOHNSON, VARGA, BRUALDIMELLENDORF}  (\textbf{Gershgorin Eigenvalue Inclusion Theorem} or \textbf{Gershgorin Disk Theorem})
	For every $A=[a_{j,k}]_{1\leq j\leq n, 1\leq k \leq n}\in  \mathbb{M}_n(\mathbb{C})$,
	\begin{align*}
		\sigma(A)\subseteq \bigcup_{k=1}^n\{z \in \mathbb{C}: |z-a_{k, k}|\leq c_k(A)\}, 
	\end{align*}
where
\begin{align*}
	c_k(A)\coloneqq\sum_{j=1, j \neq k}^{n}|a_{j,k}|, \quad \forall 1\leq k \leq n.
\end{align*}
\end{theorem}
We note that the special spectrum of a matrix and its transpose need not be same. This leads to the following problem. 
\begin{problem}
	What is noncommutative version of Gershgorin and Brauer theorems by considering deleted column sums?
\end{problem}

 \bibliographystyle{plain}

\begin{thebibliography}{10}
	
	\bibitem{BRAUER0}
	Alfred Brauer.
	\newblock Limits for the characteristic roots of a matrix.
	\newblock {\em Duke Math. J.}, 13:387--395, 1946.
	
	\bibitem{BRAUER}
	Alfred Brauer.
	\newblock Limits for the characteristic roots of a matrix. {II}.
	\newblock {\em Duke Math. J.}, 14:21--26, 1947.
	
	\bibitem{BRUALDIMELLENDORF}
	Richard~A. Brualdi and Stephen Mellendorf.
	\newblock Regions in the complex plane containing the eigenvalues of a matrix.
	\newblock {\em Am. Math. Mon.}, 101(10):975--985, 1994.
	
	\bibitem{GERSHGORIN}
	S.~A. Gershgorin.
	\newblock {\"U}ber die {Abgrenzung} der {Eigenwerte} einer {Matrix}.
	\newblock {\em Bull. Acad. Sci. URSS}, 1931(6):749--754, 1931.
	
	\bibitem{GROVEPEDERSEN}
	Karsten Grove and Gert~Kjaerg{\aa}rd Pedersen.
	\newblock Diagonalizing matrices over {C}({X}).
	\newblock {\em J. Funct. Anal.}, 59:65--89, 1984.
	
	\bibitem{HORNJOHNSON}
	Roger~A. Horn and Charles~R. Johnson.
	\newblock {\em Matrix analysis}.
	\newblock Cambridge: Cambridge University Press, 2 edition, 2013.
	
	\bibitem{KADISON2}
	Richard~V. Kadison.
	\newblock Diagonalizing matrices over operator algebras.
	\newblock {\em Bull. Am. Math. Soc., New Ser.}, 8:84--86, 1983.
	
	\bibitem{KADISON1}
	Richard~V. Kadison.
	\newblock Diagonalizing matrices.
	\newblock {\em Am. J. Math.}, 106:1451--1468, 1984.
	
	\bibitem{MARCUSMINC}
	Marvin Marcus and Henryk Minc.
	\newblock {\em A survey of matrix theory and matrix inequalities}.
	\newblock Series in {Advanced} {Mathematics}. {Boston}: {Allyn} and {Bacon},
	{Inc}., 1964.
	
	\bibitem{VARGA}
	Richard~S. Varga.
	\newblock {\em Ger{\v{s}}gorin and his circles}, volume~36 of {\em Springer
		Ser. Comput. Math.}
	\newblock Berlin: Springer, 2004.
	
\end{thebibliography}

\end{document}